\documentclass[11pt]{article}
\newcommand{\shorttitle}{Projection and exact memory in the delta rule}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.92]{helvet}

\usepackage[a4paper,textwidth=160mm,top=22mm,bottom=23mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{upquote}
\usepackage{booktabs,graphicx,enumitem}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns,angles,quotes,fit,shapes.geometric}
\usepackage{caption,fancyvrb,fvextra}
\usepackage{titlesec,fancyhdr}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{Ink}{HTML}{152C41}
\definecolor{Ocean}{HTML}{155698}
\definecolor{Ember}{HTML}{BC4815}
\definecolor{Pine}{HTML}{00756D}
\definecolor{Rose}{HTML}{AB2941}
\definecolor{Mist}{HTML}{E6EEF4}
\definecolor{Slate}{HTML}{496071}
\hypersetup{colorlinks=true,linkcolor=Ocean,urlcolor=Ocean,citecolor=Pine,pdfauthor={Ivan Litvak}}
\color{Ink}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\sffamily\thepage}}
\titleformat{\section}{\sffamily\bfseries\Large\color{Ink}}{\textcolor{Pine}{\thesection}}{.65em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{Ink}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{2.3ex plus .4ex minus .2ex}{.9ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .35ex minus .3ex}{.6ex}
\newtheoremstyle{result}{8pt}{7pt}{\normalfont}{}{\sffamily\bfseries\color{Ocean}}{.}{.55em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\setlist{leftmargin=1.5em,topsep=3pt,itemsep=2pt,parsep=2pt}
\newcommand{\paperhead}[1]{\thispagestyle{opening}
{\raggedright\sffamily\bfseries\fontsize{22}{25}\selectfont #1\par}
\vspace{3pt}
{\large Ivan Litvak}\quad{\sffamily\small\color{Slate}Independent researcher}\par
\vspace{2pt}\textcolor{Pine}{\rule{\linewidth}{1.1pt}}\par\vspace{2pt}}
\newcommand{\key}[1]{{\sffamily\bfseries\color{Pine}#1}}
\newcommand{\leanlabel}[1]{\par\smallskip{\sffamily\small\bfseries\color{Ocean}Lean 4\enspace\textbar\enspace #1}\par\nobreak}
\fvset{fontsize=\small,frame=leftline,framerule=1.2pt,rulecolor=\color{Ocean},framesep=5pt,xleftmargin=6pt,tabsize=2,formatcom=\color{Ink}}
\tikzset{every picture/.style={font=\sffamily\small,>=Latex,line cap=round,line join=round},
guide/.style={draw=Slate!45,thin},flow/.style={->,draw=Pine,line width=1.1pt},
tag/.style={font=\sffamily\bfseries\footnotesize,text=Slate}}
\newcommand{\src}[2]{\href{https://arxiv.org/abs/#1}{arXiv:#1} (#2)}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb{Z}}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2228}{\ensuremath{\vee}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2A05}{\ensuremath{\sqcap}}
\DeclareUnicodeCharacter{2A06}{\ensuremath{\sqcup}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{2022}{\ensuremath{\bullet}}
\DeclareUnicodeCharacter{27EA}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27EB}{\ensuremath{\rangle}}
\DeclareUnicodeCharacter{2016}{\ensuremath{\Vert}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{03B2}{\ensuremath{\beta}}
\DeclareUnicodeCharacter{03B4}{\ensuremath{\delta}}
\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\DeclareUnicodeCharacter{03BC}{\ensuremath{\mu}}
\DeclareUnicodeCharacter{03C4}{\ensuremath{\tau}}
\DeclareUnicodeCharacter{03C3}{\ensuremath{\sigma}}
\DeclareUnicodeCharacter{03B5}{\ensuremath{\varepsilon}}
\DeclareUnicodeCharacter{03BA}{\ensuremath{\kappa}}
\DeclareUnicodeCharacter{2080}{\ensuremath{_0}}
\DeclareUnicodeCharacter{2081}{\ensuremath{_1}}
\DeclareUnicodeCharacter{2082}{\ensuremath{_2}}
\DeclareUnicodeCharacter{2205}{\ensuremath{\emptyset}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{220F}{\ensuremath{\prod}}
\usepackage{needspace}
\newenvironment{plate}{\par\smallskip\noindent\begin{minipage}{\linewidth}\centering}{\end{minipage}\par\smallskip}
\AtBeginEnvironment{Verbatim}{\needspace{5\baselineskip}}
\fvset{samepage=true}
\hypersetup{pdftitle={Which directions can a delta-rule memory discard?}}
\begin{document}
\paperhead{Which directions can a delta-rule\\memory discard?}
\key{Abstract.} An update to a matrix memory can reveal an old write that every current query misses. We compute the exact continuous memory at any remaining horizon for finite write labels with independent real values. A graph describes all future tests, and a single fixed word fills the resulting rank space. We then study orthogonal projection of the keys without rescaling. A plane that minimizes the squared projection error of all keys can reverse a unit readout. Two alternating keys already give the worst order of erasure error at every length. With bounded new writes, scalar retention at most $a$, discarded key norm at most $\delta$ and $T\ge2$ steps, the worst retained error is within constant factors of $a\sqrt L\min(1,L\delta^2)$, where $L$ is the smaller of $T-1$ and the geometric memory length. A weighted energy estimate and a comparison of impulse responses give the two bounds.

{\small\color{Slate}Ivan Litvak posed the research task and provided resources. Codex (GPT-6.3 Astra, Persistent and Light) developed the arguments, checked sources, formalized the results in Lean, and prepared the text and figures. Five Light proof tasks used 127,051 uncached input and 45,084 output tokens in about 1,622 summed agent-seconds, including parallel work. Full article totals are unavailable. No human mathematical review has taken place.\par}

\section{A plane that keeps 99.99\% of each key's energy}
A memory stores a vector $x$. Erasing a unit direction $k$ replaces $x$
by $x-k(k^\top x)$. To save one coordinate, keep a plane and use the
projection of $k$ in the same formula. Suppose every key is just $0.01$
away from the plane. How wrong could a readout in that plane be?

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[Slate,thin] (0,0)--(11,0);
\foreach \x/\v in {0/{-1},5.5/0,11/{+1}}{
  \draw[Slate] (\x,-.12)--(\x,.12) node[below=7pt] {$\v$};}
\draw[Ember,line width=4.7pt] (0,.52)--(1.36,.52);
\draw[Ocean,line width=4.7pt] (9.64,.52)--(11,.52);
\node[above=2pt,text=Ember] at (.68,.52) {full};
\node[above=2pt,text=Ocean] at (10.32,.52) {projected};
\draw[<->,Pine,thick] (1.5,.52)--(9.5,.52)
 node[midway,fill=white,inner sep=3pt] {gap $>1.50$};
\end{tikzpicture}
\captionof{figure}{A unit query reads two states that began at the same
unit vector. After 400,000 erasures the answers lie in the indicated
opposite intervals, even with the best plane for the keys. Theorem~\ref{thm:rotation}
gives the explicit example with 50 turns.}
\label{fig:open-memory}
\end{plate}
The full memory can place information outside the plane and later bring
it back. A projection omits both steps of that exchange. We first ask
which exchanges matter for \emph{exact} answers on every continuation.
Then we measure how large a return can be, first during erasures alone
and then when new values continually supply energy.

The three questions have different input assumptions. Exact storage
allows unbounded real values with a fixed finite list of write types.
Error estimates concern one row with unit keys and norm-bounded data.
In every case the query is separate from the write.
\clearpage
\section{How many real coordinates must a memory retain?}
\label{sec:observable}

A write can be invisible now and readable one step later. Consider a single
row in two dimensions, with query \(q=e_2\). Start at zero and write the
value \(1\) along \(e_1\). The answer is zero. Now erase along
\(k=(e_1+e_2)/\sqrt2\). The row becomes
\[
 e_1^\top-(e_1^\top k)k^\top=(1/2,-1/2).
\]
The new answer is \(-1/2\). The second operation has made part of the first
write visible. To decide what to store, we must account for every allowed
way to expose a past write.

\begin{plate}
\begin{tikzpicture}[>=Stealth,font=\small]
\begin{scope}[scale=1.65]
 \draw[->,Ink] (-.25,0)--(1.5,0) node[right] {$e_1$};
 \draw[->,Ink] (0,-.78)--(0,1.13) node[above] {$q=e_2$};
 \draw[dashed,Pine] (-.22,-.22)--(.95,.95) node[right] {$k$};
 \draw[->,very thick,Ocean] (0,0)--(1,0) node[above] {$x_1$};
 \draw[->,thick,dashed,Ember] (1,0)--(.5,-.5);
 \draw[->,very thick,Ocean] (0,0)--(.5,-.5) node[below right] {$x_2$};
 \draw[dotted,thick,Rose] (.5,-.5)--(0,-.5) node[left] {$-\tfrac12$};
 \fill[Rose] (0,-.5) circle (1.4pt);
\end{scope}
\begin{scope}[shift={(5.2,0)}]
 \node[circle,draw=Ocean,thick,minimum size=10mm] (i) at (0,0) {$1$};
 \node[circle,draw=Ember,thick,minimum size=10mm] (j) at (3,0) {$2$};
 \node[draw=Pine,thick,minimum size=9mm] (q) at (6,0) {$q$};
 \draw[->,thick,Ink] (i)-- node[above] {$e_1^\top k\ne0$} (j);
 \draw[->,thick,Ink] (j)-- node[above] {$k^\top q\ne0$} (q);
 \draw[dashed,Slate!80,thick] (i.south) to[bend right=27]
   node[midway,below,text=Ink] {$e_1^\top q=0$} (q.south);
 \node[above=6mm of j] {a path through the erasure};
\end{scope}
\end{tikzpicture}
\captionof{figure}{The dashed orange displacement subtracts the component along
\(k\). Its vertical component exposes the old write. The solid arrows on
the right trace the two nonzero couplings responsible for the new answer.}
\label{fig:obs-path}
\end{plate}

\subsection{The interface and its graph}

Let \(I\) be a finite set of write labels and \(Q=(q_j)_{j\in J}\) a finite
list of query columns in \(\mathbb R^d\). Each label \(i\) fixes two columns
\(w_i,k_i\in\mathbb R^d\) and scalars \(a_i,b_i,c_i\) with \(a_i b_i\ne0\).
From \(S=0\in\mathbb R^{m\times d}\), a write with value \(v\in\mathbb R^m\)
updates the state by
\begin{equation}\label{eq:obs-write}
 S' = a_i S + (b_i v-c_i S k_i)w_i^\top .
\end{equation}
All words of labels are allowed, including repetitions. Each occurrence
receives its own freely chosen value. A query returns \(S q_j\) without
changing \(S\).

Write \(S(h)\) for the state after a history \(h\). An encoding \(E(h)\)
is \emph{sufficient} if \(E(h)=E(h')\) implies
\[
 S(ht)q_j=S(h't)q_j
 \qquad\text{for every continuation \(t\) and every \(j\in J\)}.
\]
Here \(t\) includes its values and may be empty. A continuous encoding into
\(\mathbb R^k\) is continuous in all the values on each fixed label word.
We impose no regularity on the decoder. Even an encoding computed from the
entire history must obey the lower bound below.

To find the writes that can influence a query, mark \(i\) when
\(w_i^\top q_j\ne0\) for some \(j\). Draw the directed edge
\[
 i\longrightarrow \ell
 \quad\Longleftrightarrow\quad c_\ell w_i^\top k_\ell\ne0.
\]
Let \(A\) consist of the labels that can reach a marked label by a path of
length zero or more. Form the matrices
\[
 W=[w_i]_{i\in I},\qquad
 D=[\,Q,\ (k_i)_{i\in A,\ c_i\ne0}\,],\qquad
 r=\operatorname{rank}(W^\top D).
\]
The columns of \(D\) collect the tests we need. The rank counts how many
independent responses the writes can produce on those tests.

\begin{theorem}[Minimum continuous memory]\label{thm:obs-min}
The least \(k\) for which a continuous sufficient encoding exists is \(mr\).
A recurrent linear update attains this dimension. If every value coordinate
instead has \(M\ge1\) distinct choices, a sufficient encoding requires at least
\(M^{mr}\) distinct states, even without continuity. The latter claim
concerns exact answers of the real recurrence.
\end{theorem}

In Lean, \texttt{s.pairing} has entries \(w_i^\top D_j\).
The continuous statement in \texttt{Memory/Minimum.lean} reads
\begin{Verbatim}[fontsize=\small]
theorem minimum (m : ℕ) :
    IsLeast {k : ℕ | ∃ E : List (I × (Fin m → ℝ)) → (Fin k → ℝ),
      ContinuousWords E ∧ s.Sufficient E} (m * s.pairing.rank) := by
\end{Verbatim}
The predicate \texttt{ContinuousWords} permits a separate continuous
parameterization at each occurrence. The coordinate projections from the
product of all value spaces recover independent variation. Conversely,
ordinary continuity on that product implies continuity after any such
parameterization.

\subsection{Which tests can a continuation perform?}

For two histories followed by the same write, their state difference is
multiplied on the right by
\[
 L_i=a_i I_d-c_i k_i w_i^\top.
\]
The new value cancels. A continuation with labels \(i_1,\ldots,i_t\)
therefore tests the old difference against \(L_{i_1}\cdots L_{i_t}q_j\).
Let \(\mathcal O\) be the span of these columns over all lengths, including
zero. It contains \(Q\) and is stable under each \(L_i\), since left
multiplication prepends a label. Any stable subspace containing \(Q\)
contains all the products by induction.

\begin{lemma}\label{lem:obs-graph}
The test space \(\mathcal O\) is the column span of \(D\).
\end{lemma}
\begin{proof}
To expose a new test, compare two continuations differing by one initial
write. Whenever \(x\in\mathcal O\) and \(c_i w_i^\top x\ne0\), their
linear combination gives
\[
 k_i=\frac{a_i x-L_i x}{c_i w_i^\top x}\in\mathcal O .
\]
For a marked \(i\) with \(c_i\ne0\), take a witnessing query as \(x\).
For an edge \(i\to\ell\) going one step closer to a marked vertex, the edge
itself guarantees \(c_\ell\ne0\). Induction supplies \(x=k_\ell\).
If \(c_i\ne0\), the same formula now supplies \(k_i\).
This proves the first inclusion, \(\operatorname{span}D\subseteq\mathcal O\).

Conversely, if \(i\notin A\), then \(w_i^\top D=0\). A nonzero entry
would mark \(i\) or give an edge to \(A\). Hence \(L_i\) acts by \(a_i\)
on the column span of \(D\). The same holds when \(c_i=0\). In every
other case \(k_i\) is a column of \(D\), so the correction stays in the
span. This proves stability and thus the reverse inclusion.
\end{proof}

A row difference vanishes on every actual continuation precisely when it
vanishes on \(D\). In particular, a difference detected on a column of
\(D\) must be detected by at least one actual word and query. The graph
argument uses linear combinations only to establish this implication.

\subsection{A recurrent realization in \texorpdfstring{\(mr\)}{mr} coordinates}

Each row of \(S\) is a linear combination of the rows of \(W^\top\)
by~\eqref{eq:obs-write}. Thus each row of \(SD\) belongs to the row space
of \(W^\top D\). Choose a basis of that space as the rows of \(G\).
Let \(f_i\in\mathbb R^{1\times r}\) be the coordinates of \(w_i^\top D\)
and write \(g_j\) for column \(j\) of \(G\). Storing \(SD=ZG\) requires
only the unique coordinate matrix \(Z\in\mathbb R^{m\times r}\).
For a column \(k_i\) included in \(D\), denote the corresponding column
of \(G\) by \(g_{k_i}\).

\begin{plate}
\begin{tikzpicture}[>=Stealth,font=\small]
 \node[draw=Ocean,thick,minimum width=29mm,minimum height=14mm] (z) at (0,0)
   {$Z\quad(m\times r)$};
 \node[draw=Pine,thick,minimum width=21mm,minimum height=10mm] (k) at (3.6,0) {$Zg_{k_i}$};
 \node[draw=Ember,thick,minimum height=10mm] (r) at (7.3,0) {$b_i v-c_i Zg_{k_i}$};
 \node[draw=Ocean,thick,minimum height=14mm,minimum width=18mm] (zp) at (11,0) {$Z'$};
 \draw[->,Ink,thick] (z)--node[above] {read} (k);
 \draw[->,Ink,thick] (k)--(r);
 \draw[->,Ember,thick] (r)--node[above] {$\times f_i$} (zp);
 \draw[->,Ocean,thick] (z.south)--++(0,-.65)-| (zp.south);
 \node[fill=white,text=Ocean] at (5.5,-1.35) {carry \(a_i Z\) and add the correction};
 \draw[->,Pine,thick] (7.3,1.25) node[above] {new value \(v\)} --(r);
\end{tikzpicture}
\captionof{figure}{An active correction reads one column combination and
writes one outer product. Both paths end in the same \(m\times r\) array.
The row \(f_i\) and the read column \(g_{k_i}\) are fixed in advance.}
\label{fig:obs-realize}
\end{plate}

Multiplying~\eqref{eq:obs-write} by \(D\) gives the coordinate update
\[
 Z'=a_i Z+(b_i v-\gamma_i(Z))f_i,\qquad
 \gamma_i(Z)=
 \begin{cases}
 c_i Zg_{k_i},&i\in A,\ c_i\ne0,\\
 0,&\text{otherwise}.
 \end{cases}
\]
Indeed, an inactive row has \(f_i=0\), so any omitted feedback would
multiply zero. Starting at zero, we preserve \(ZG=SD\) at every step.
The answer to query \(j\) is \(Zg_j\). Equal coordinate arrays evolve
identically on all common continuations. Each update is linear in the pair
\((Z,v)\), giving continuity on every fixed word. This proves the upper
bound, including the case \(r=0\).

\subsection{One word reaches all coordinate arrays}

Choose \(r\) different labels \(i_1,\ldots,i_r\) whose rows \(f_{i_j}\)
form a basis of \(\mathbb R^{1\times r}\). We use this one word throughout.
At step \(j\), the earlier values have already determined \(Z_{j-1}\).
We can prescribe any coefficient vector \(u_j\) of the new row by taking
\[
 v_j=\frac{u_j+\gamma_{i_j}(Z_{j-1})}{b_{i_j}}.
\]
The final array is then
\[
 Z_r=\sum_{j=1}^r
 \left(\prod_{\ell=j+1}^r a_{i_\ell}\right) u_j f_{i_j}.
\]
Every product is nonzero. Expanding a target array row by row in this
basis and dividing by the displayed products determines all \(u_j\).
The sequential formula recovers all \(v_j\) uniquely. Thus the map
\(\Phi:(v_1,\ldots,v_r)\mapsto Z_r\) is a linear bijection. This argument
requires no inverse for any \(L_i\).

\begin{plate}
\begin{tikzpicture}[>=Stealth,font=\small]
 \node at (1.55,2.1) {three independent rows};
 \foreach \i in {1,2,3}{
  \node[Ocean] at (\i,1.53) {$v_{\i}$};
  \node[Ink] at (.22,{1.55-.68*\i}) {$u_{\i}$};
  \foreach \j in {1,2,3}{
   \pgfmathsetmacro{\yy}{1.55-.68*\i}
   \ifnum\j>\i
    \node[Slate] at (\j,\yy) {$0$};
   \else
    \ifnum\j=\i
     \node[draw=Ocean,fill=Ocean!8,minimum width=8mm,minimum height=5mm]
       at (\j,\yy) {$b_{i_{\i}}$};
    \else
     \node[Ember] at (\j,\yy) {$*$};
    \fi
   \fi
  }
 }
 \draw[->,thick,Ink] (3.65,.7)--(4.7,.7);
 \node[align=center] at (5.95,.7) {target\\array \(Z_r\)};
 \draw[->,very thick,Ocean] (7,.7)--(9.6,.7) node[midway,above] {\(\Phi^{-1}\)};
 \node[align=center] at (10.45,.7) {write\\values};
 \draw[->,thick,Pine] (11.22,.7)--(12.75,.7) node[midway,above] {\(E\)};
 \node[draw=Pine,minimum size=9mm] at (13.32,.7) {\(z\)};
 \draw[decorate,decoration={brace,mirror,amplitude=4pt},Ink] (5,-.05)--(13.75,-.05);
 \node at (9.38,-.57) {distinct targets force distinct encodings};
\end{tikzpicture}
\captionof{figure}{For \(r=3\), the boxed diagonal blocks multiply by
nonzero scalars. Stars mark possible contributions from earlier inputs. Solving from top
to bottom supplies the values that realize a chosen target. Any sufficient
encoding must keep these targets distinguishable.}
\label{fig:obs-inject}
\end{plate}

If two targets differ then \(Z_r G\) differs, since \(G\) has independent
rows. Lemma~\ref{lem:obs-graph} supplies a distinguishing continuation
and query. For any sufficient \(E\), the map taking a target to the encoding
of the word with values \(\Phi^{-1}(Z_r)\) is therefore injective.
If \(E\) is continuous on this fixed word, we have produced a continuous
injection \(\mathbb R^{mr}\to\mathbb R^k\).

\subsection{Why a continuous injection cannot reduce dimension}

The next argument uses the cube fixed point theorem and the elementary
dimension bound for Lipschitz images. The encoding itself may have no
Lipschitz bound. We construct a different map to which that bound applies.

\begin{lemma}\label{lem:obs-dim}
If \(f:\mathbb R^n\to\mathbb R^k\) is continuous and injective, then \(n\le k\).
\end{lemma}
\begin{proof}
The case \(n=0\) is immediate. Use the maximum norm and restrict \(f\) to
\(C=[0,1]^n\). Compactness and injectivity give a number \(\eta>0\) such that
\[
 \|x-x'\|_\infty\ge\tfrac14
 \quad\Longrightarrow\quad
 \|f(x)-f(x')\|_\infty\ge\eta
 \qquad (x,x'\in C).
\]
Indeed, the distance on the right attains a positive minimum on the closed
set of such pairs in \(C^2\).

We need an approximate inverse that is Lipschitz on all of \(\mathbb R^k\).
For \(L=1/\eta\) and each coordinate \(i\) define
\[
 g_i(y)=\inf_{x'\in C}\bigl(x'_i+L\|y-f(x')\|_\infty\bigr).
\]
Every candidate is \(L\)-Lipschitz in \(y\). Taking the infimum preserves
the two inequalities obtained by exchanging \(y\) and \(y'\) in the triangle
inequality, so \(g=(g_i)_i\) is \(L\)-Lipschitz in maximum norm. At
\(y=f(x)\), the choice \(x'=x\) gives the upper bound in
\begin{equation}\label{eq:obs-envelope}
 x_i-\tfrac14\le g_i(f(x))\le x_i .
\end{equation}
For the lower bound, nearby \(x'\) already have \(x'_i\ge x_i-1/4\).
For all remaining \(x'\), the distance penalty alone is at least one.

\begin{plate}
\begin{tikzpicture}[>=Stealth,font=\small]
 \begin{scope}[scale=3.1]
  \fill[Mist!12] (0,0) rectangle (1,1);
  \draw[Ink] (0,0) rectangle (1,1);
  \fill[Ocean!18] (0,0) rectangle (.5,.5);
  \draw[dashed,Ocean,thick] (0,0) rectangle (.5,.5);
  \fill[Pine] (.34,.27) circle (.017);
  \node[below right,Pine] at (.34,.27) {$y$};
  \draw[Ember,very thick] (.34,.27) rectangle (.59,.52);
  \draw[->,Ember,thick] (.34,.27)--(.52,.46);
  \node[above,Ink] at (.5,1) {$C$};
  \node[left] at (0,.5) {$\frac12$};
  \node[below] at (.5,0) {$\frac12$};
 \end{scope}
 \begin{scope}[shift={(4.4,0)}]
  \node[anchor=west,Ocean] at (0,2.85) {Choose any \(y\in(0,1/2)^n\).};
  \node[anchor=west,Ember] at (0,2.1) {\(0\le x-g(f(x))\le\tfrac14\mathbf 1\).};
  \node[anchor=west] at (0,1.35) {\(H_y(x)=y+x-g(f(x))\) stays in the cube.};
  \draw[->,Ink,thick] (.18,1.01)--(.18,.45);
  \node[anchor=west,Pine] at (.4,.32) {A fixed point gives \(g(f(x))=y\).};
 \end{scope}
\end{tikzpicture}
\captionof{figure}{The blue square shows possible targets in two dimensions.
For a fixed target, the orange square contains every value of \(H_y\).
Its side length \(1/4\) comes from the one-sided approximation
in~\eqref{eq:obs-envelope}.}
\label{fig:obs-cover}
\end{plate}

For any \(y\in(0,1/2)^n\), the continuous map
\(H_y(x)=x-g(f(x))+y\) sends \(C\) into itself by~\eqref{eq:obs-envelope}.
Brouwer's fixed point theorem on the cube~\cite{harfe} supplies \(x=H_y(x)\), so
\(y=g(f(x))\). The image of \(g\) contains the whole open cube.
Its Hausdorff dimension is at least \(n\), since every open ball in
\(\mathbb R^n\) has dimension \(n\). It is at most \(k\), since applying
\(g\) to a cover multiplies diameters by at most \(L\). Thus \(n\le k\).
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:obs-min}]
Applying Lemma~\ref{lem:obs-dim} to the injection from the fixed word
gives \(k\ge mr\), matching the recurrent realization.

For discrete inputs, restrict the same bijection \(\Phi\) to the
\(M^{mr}\) permitted value arrays. Their targets remain distinct.
The alphabet may depend on both the label and the coordinate. To realize
a distinguishing continuation, choose any permitted values on its labels
and use the same choices on both histories. The values cancel from the
difference, so the argument works even if zero is unavailable.
For \(M\ge1\), a binary memory of \(B\) bits must therefore satisfy
\(2^B\ge M^{mr}\), or \(B\ge\lceil mr\log_2 M\rceil\).
This proves necessity only in the discrete case.
\end{proof}

The lower bounds rely on independent values and the freedom to issue the
distinguishing queries. Coupling keys, values and queries through one input
can remove those histories. Rounding the state can also change which
histories agree. The coordinate realization still gives exact answers on
any restricted input family governed by the same real update.

\section{How much of the past can the next \texorpdfstring{\(H\)}{H} writes reveal?}
\label{sec:horizon}

Consider four columns with \(w_i=e_i\), \(a_i=b_i=1\) and one query
\(q=e_4\). Set \(c_1=0\) and take \(c_i=1,\ k_i=e_{i-1}\) for \(i=2,3,4\).
Write \(v\) at label \(1\) from zero and pause. The answer is zero.
Three further writes at \(2,3,4\), all with value zero, give the answer
\(-v\). Each reads the preceding column and subtracts it from the next.
With only two writes left, no continuation can transmit \(v\) to column four.

\begin{plate}
\begin{tikzpicture}[>=Stealth,font=\small]
\foreach \i/\val in {1/v,2/-v,3/v,4/-v}{
 \node[circle,draw=Ocean,thick,minimum size=8mm] (n\i) at (1.5*\i,0) {\(\i\)};
 \node[text=Ocean] at (1.5*\i,.83) {\(\val\)};
}
\foreach \i/\j in {1/2,2/3,3/4}{
 \draw[->,thick,Ember] (n\i)--(n\j);
}
\draw[Pine,thick] (n4) circle (.49);
\node[Pine] at (6,-.92) {query};
\node[Slate] at (2.95,-.92) {successive writes};
\node at (7.5,1.35) {\(H\)};
\node at (10.1,1.35) {columns of \(D_H\)};
\node at (12.7,1.35) {\(r_H\)};
\foreach \h in {0,1,2,3}{
 \pgfmathtruncatemacro{\rankh}{\h+1}
 \node at (7.5,.72-.62*\h) {\(\h\)};
 \node at (12.7,.72-.62*\h) {\(\rankh\)};
 \foreach \j in {0,...,\h}{
  \pgfmathtruncatemacro{\colh}{4-\j}
  \ifnum\j=\h
    \node[draw=Ember,fill=Ember!10,thick,minimum width=8mm,minimum height=5mm]
      at (8.6+\j,.72-.62*\h) {\(e_{\colh}\)};
  \else
    \node[fill=Ocean!10,minimum width=8mm,minimum height=5mm]
      at (8.6+\j,.72-.62*\h) {\(e_{\colh}\)};
  \fi
 }
}
\end{tikzpicture}
\captionof{figure}{Read the path forward to follow the value, then backward
from the query to find the required columns. Each outlined entry adds one
independent test. Here \(W=I_4\), so \(r_H=\min(4,H+1)\).}
\end{plate}

Return to the general system of Section~\ref{sec:observable}. At a chosen
boundary the past may have any length. Two histories with the same code
must give equal answers after every common continuation of at most \(H\)
writes, including an immediate query. Write \(\ell(i)\) for the shortest
directed distance from \(i\) to a marked vertex, with value \(\infty\)
if none is reachable. Put
\[
 D_H=[\,Q,\ k_i\ \text{for }c_i\ne0,\ \ell(i)<H\,],
 \qquad r_H=\operatorname{rank}(W^\top D_H).
\]
In particular \(D_0=Q\). The ranks increase weakly as columns are added.
They reach \(r\) by \(H=|I|\), since a shortest path never repeats a vertex.

\begin{theorem}[Memory at a boundary]\label{thm:horizon}
For every \(H\ge0\), the least number of real coordinates in a sufficient
encoding continuous in the values on each fixed past word is \(m r_H\).
The decoder may be arbitrary.
\end{theorem}

In \texttt{Memory/Horizon.lean}, \texttt{SufficientH} bounds the length
of the continuation and \texttt{pairingH} records \(W^\top D_H\).
\begin{Verbatim}[fontsize=\small]
theorem minimumH (H m : ℕ) :
    IsLeast {k : ℕ | ∃ E : List (I × (Fin m → ℝ)) → (Fin k → ℝ),
      ContinuousWords E ∧ s.SufficientH H E} (m * (s.pairingH H).rank) := by
\end{Verbatim}

\begin{proof}
\emph{Count the steps needed to expose a key.}
Let \(\mathcal O_H\) span all \(L_{i_1}\cdots L_{i_t}q_j\) with \(t\le H\).
Prepending one write gives
\[
 \mathcal O_0=\operatorname{span}Q,\qquad
 \mathcal O_{H+1}=\mathcal O_H+\sum_{i\in I} L_i\mathcal O_H .
\]
We show inductively that \(\mathcal O_H=\operatorname{span}D_H\).
The base case is immediate. For a column \(x\) of \(D_H\), the only
possible new direction in \(L_ix=a_ix-c_i(w_i^\top x)k_i\) is \(k_i\).
If its coefficient is nonzero, either \(x\) is a query marking \(i\),
or \(x=k_j\) gives an edge \(i\to j\) with \(\ell(j)<H\).
Thus \(\ell(i)\le H\), placing the direction in \(D_{H+1}\).

Conversely, for any key in \(D_{H+1}\), take a witnessing query \(x\)
if \(i\) is marked. Otherwise follow a shortest path one edge to \(j\).
Then \(c_j\ne0\) by the edge definition and \(\ell(j)<H\), so \(x=k_j\)
belongs to \(D_H\). In both cases
\[
 k_i=\frac{a_i x-L_i x}{c_i w_i^\top x}\in\mathcal O_{H+1}.
\]
This proves the span identity. Since common future values cancel from
state differences, two histories agree on every allowed answer exactly
when their matrices \(SD_H\) coincide.

\emph{Store the tests and shorten the horizon.}
Every row of \(S\) belongs to the span of the \(w_i^\top\) by
\eqref{eq:obs-write}. Thus each row of \(SD_H\) lies in the row space
of \(W^\top D_H\). Its coordinates in a fixed basis depend continuously
on past values and use \(r_H\) reals per row. They recover all immediate
answers. For \(H\ge1\), the inclusion \(L_i\mathcal O_{H-1}\subseteq
\mathcal O_H\) supplies a fixed matrix \(C_{i,H}\) with
\(L_iD_{H-1}=D_H C_{i,H}\). After a write, compute
\[
 S'D_{H-1}=(SD_H)C_{i,H}+b_i v\,w_i^\top D_{H-1}.
\]
Taking coordinates in the next basis leaves \(m r_{H-1}\) reals.
This procedure spends one unit of the remaining horizon per write.
The bound measures storage at the chosen boundary. Preparing that code
from a long past can use the full realization of Theorem~\ref{thm:obs-min}.

\emph{Force all these coordinates to vary independently.}
Deleting the extra columns maps the row space of \(W^\top D\) onto that
of \(W^\top D_H\), since it sends each generating row to its counterpart.
Lift a basis through this map and extend linearly. Applied row by row,
this gives a continuous lift of any \(m\times r_H\) coordinate array to
full coordinates. The inverse of the fixed-word bijection \(\Phi\) from
Section~\ref{sec:observable} supplies past values continuously realizing
that lift. Distinct starting arrays give different \(SD_H\), so every
sufficient code separates the resulting histories. Composition gives a
continuous injection \(\mathbb R^{m r_H}\to\mathbb R^k\).
Lemma~\ref{lem:obs-dim} yields \(k\ge m r_H\).
\end{proof}

\section{When does a projected model give exactly the same answers?}
\label{sec:projection}
The minimum in Theorem~\ref{thm:obs-min} allows a change of state
coordinates. A different design problem arises when the update is fixed
and the only freedom is to choose a projection. Which inner products
must that projection preserve?

It costs little to compare two systems directly. Give them the same labels,
query indices and scalars $a_i,b_i$, with $a_i b_i\ne0$. Write tildes for the
second system. Allow different $c_i$ and $\tilde c_i$, keys, write directions,
queries and even column dimensions. Both systems start at zero and see the
same input values. One scalar row suffices for this comparison. An equality
for scalar rows holds componentwise for any number of rows. Conversely,
with at least one row, any scalar experiment can be performed in that row.

\begin{theorem}[A finite test for equality]\label{thm:compare}
All answers agree on every history if and only if
\begin{align}
 w_i^\top q_j &=\tilde w_i^\top\tilde q_j
     &&\text{for all $i,j$},\label{eq:direct}\\
 c_l w_i^\top k_l &= \tilde c_l\tilde w_i^\top\tilde k_l
     &&\text{for all $i$ and $l\in A$}.\label{eq:coupling}
\end{align}
Only the active set of the first system is needed.
\end{theorem}
\leanlabel{Memory/Equivalence.lean \quad The two rows of tests define Matches}
\begin{Verbatim}[fontsize=\footnotesize]
def Matches : Prop :=
  (∀ i j, s.w i (s.q j) = r.w i (r.q j)) ∧
  (∀ i l, s.Active l → s.c l * s.w i (s.k l) = r.c l * r.w i (r.k l))

theorem same_iff (ha : ∀ i, s.a i = r.a i) (hb : ∀ i, s.b i = r.b i) :
    s.SameAnswers r ↔ s.Matches r := by
\end{Verbatim}

\begin{proof}
Let $L_t$ denote the ordered product of the $L_i$ along a future label
word $t$, with empty product $I$. Define the response
$h_i(t,j)=w_i^\top L_t q_j$. Writing a one at $i$ and only zeros on $t$
returns $b_i h_i(t,j)$. Since the nonzero $b_i$ agree, equality on all
inputs forces equality of the two response families. This also suffices.
A general word is a sum of contributions of individual writes, each
scaled by its own $b_i v$ with the appropriate remaining word.

Prepending a single label $l$ gives
\begin{equation}\label{eq:pre}
 h_i(lt,j)=a_l h_i(t,j)-(c_l w_i^\top k_l) h_l(t,j).
\end{equation}
A label $l$ is active exactly when some $h_l(t,j)$ is nonzero.
For an inactive label, $w_l^\top$ vanishes on the test space by
Lemma~\ref{lem:obs-graph}. In the other direction a marked label already
has a nonzero response at the empty word. If $i\to l$ and $h_l(t,j)\ne0$,
either $h_i(t,j)$ is already nonzero or~\eqref{eq:pre} makes $h_i(lt,j)$
nonzero. Induction along a path proves the assertion.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\node[draw=Ocean,circle,thick,minimum size=9mm] (i) at (.6,.3) {$i$};
\node[draw=Ember,circle,thick,minimum size=9mm] (l) at (5.5,-.45) {$l$};
\node[draw=Pine,thick,minimum height=9mm,minimum width=14mm] (q) at (11.6,.3) {$q_j$};
\draw[flow] (i) to[bend left=19] node[midway,above] {carry $a_l h_i(t,j)$} (q);
\draw[Ocean,thick,->] (i)--node[midway,below=2pt] {$-c_l w_i^\top k_l$} (l);
\draw[Ember,thick,->] (l)--node[midway,below=2pt] {response $h_l(t,j)$} (q);
\end{tikzpicture}
\captionof{figure}{Inserting the label $l$ produces two contributions.
The upper one is known from the shorter word. Subtracting it isolates the
coupling on the lower path whenever its remaining response is nonzero.}
\label{fig:comparison}
\end{plate}
For necessity, the empty word gives~\eqref{eq:direct}. For $l\in A$,
choose a continuation making $h_l(t,j)\ne0$. Subtract the two instances
of~\eqref{eq:pre} and divide by this response to obtain~\eqref{eq:coupling}.

For sufficiency use induction on the continuation length. At the next
step the two carry terms agree by induction, as do the shorter responses
from $l$. If $l$ is active, their multipliers agree by~\eqref{eq:coupling}.
If $l$ is inactive, both shorter responses are zero. This proves equality
of every response.
\end{proof}

\begin{corollary}[Projection without rescaling]\label{cor:projection}
Take an orthogonal projector $P$ and replace all $w_i,k_i,q_j$ by their
projections, keeping every scalar unchanged. If $w_i=k_i$ and $c_i\ne0$
for all $i$, exact preservation of all answers is equivalent to
\[
       Pk_i=k_i\quad(i\in A),\qquad
       k_i^\top Pq_j=0\quad(i\notin A,\ j\in J).
\]
\end{corollary}
\begin{proof}
In~\eqref{eq:coupling} choose $i=l\in A$. Cancel $c_i$ to obtain
$\|k_i\|^2=\|Pk_i\|^2$. Orthogonality forces the discarded component
to vanish. For $i\notin A$, equation~\eqref{eq:direct} gives the second
condition because the original inner product is zero. Conversely the
two conditions give~\eqref{eq:direct}. The equality $Pk_l=k_l$ for every
active $l$ gives $\langle Pk_i,Pk_l\rangle=\langle k_i,k_l\rangle$
for all $i$, proving~\eqref{eq:coupling}.
\end{proof}

An inactive key may become visible under projection. For example, with
one key $e_1$ and query $e_2$ the original answer is always zero.
Projection onto the line through $e_1+e_2$ creates an inner product of
$1/2$. Thus the second condition matters even in a one-key system.

\section{Can an optimal key plane reverse the answer?}
\label{sec:rotation}

Take a unit key whose third coordinate is \(\delta\). Its projection onto
the \(xy\)-plane loses only \(\delta^2\) of its squared norm. Now let the
key travel around a circle at that height. After enough turns, a query
can return almost \(-1\) in the original system and almost \(+1\) in
the projected system. Even knowing the whole sequence in advance, a
linear plane chosen to minimize the total squared projection error of the keys
selects precisely this \(xy\)-plane.

Fix integers \(N\ge1\) and \(T>2N\). Put
\[
 \delta=\frac1{2N},\qquad s=\sqrt{1-\delta^2},\qquad
 h=\frac{2\pi N}{T},\qquad \theta_j=jh .
\]
Use the radial and tangential unit vectors
\[
 n(\theta)=(\cos\theta,\sin\theta,0),\qquad
 m(\theta)=(-\sin\theta,\cos\theta,0).
\]
Let \(P(x,y,z)=(x,y,0)\), \(q=m(0)\), and \(k(\theta)=s n(\theta)+\delta e_3\).
The two systems start at \(x_0=y_0=q\). On step \(j=1,\ldots,T\), set
\(k_j=k(\theta_j)\), \(p_j=Pk_j=s n(\theta_j)\), and apply
\begin{equation}\label{eq:rot-path}
 x_j=x_{j-1}-k_j(k_j^\top x_{j-1}),\qquad
 y_j=y_{j-1}-p_j(p_j^\top y_{j-1}).
\end{equation}
The projected key keeps length \(s\). This length will determine exactly
how much of the radial component survives each step.

\begin{theorem}[A rotating family]\label{thm:rotation}
The uncentered second moment of the \(T\) keys is
\[
 \frac1T\sum_{j=1}^T k_j k_j^\top
   =\operatorname{diag}(s^2/2,s^2/2,\delta^2).
\]
The unique plane through the origin minimizing the sum of squared distances from the keys
is the \(xy\)-plane, with mean squared loss \(\delta^2\). Nevertheless,
\[
 q^\top y_T-q^\top x_T
 \ \ge\ 2-\frac{2\pi^2}{T\delta^2}.
\]
\end{theorem}

In \texttt{Memory/Rot.lean}, \texttt{angle N T} is the single step \(h\).
The functions \texttt{compact} and \texttt{full} iterate the two updates
in~\eqref{eq:rot-path}. The signed inequality reads
\begin{Verbatim}[fontsize=\small]
theorem gap (hn : 0 < N) (ht : 2*N < T) :
    2 - 2 * π^2 / (T * delta N^2) ≤
      dot (compact (scale N) (delta N) (angle N T) T) query -
      dot (full (scale N) (delta N) (angle N T) T) query := by
\end{Verbatim}

\subsection{What the second moment detects}

\begin{plate}
\begin{tikzpicture}[>=Stealth,font=\small]
\begin{scope}[x={(2.35cm,0cm)},y={(0.65cm,0.86cm)},z={(0cm,3.0cm)}]
 \fill[Ocean!7] (-1.17,-1.17,0)--(1.17,-1.17,0)--(1.17,1.17,0)--(-1.17,1.17,0)--cycle;
 \draw[->,Ink] (-1.15,0,0)--(1.32,0,0) node[right] {$x$};
 \draw[->,Ink] (0,-1.15,0)--(0,1.4,0) node[right] {$y$};
 \draw[->,Ink] (0,0,0)--(0,0,.95) node[above] {$e_3$};
 \draw[Ocean,dashed,thick] plot[domain=0:360,samples=73,variable=\t]
   ({sqrt(.75)*cos(\t)},{sqrt(.75)*sin(\t)},0);
 \draw[Ember,thick] plot[domain=0:360,samples=73,variable=\t]
   ({sqrt(.75)*cos(\t)},{sqrt(.75)*sin(\t)},.5);
 \foreach \t in {0,30,...,330}{
  \draw[Mist,densely dotted] ({sqrt(.75)*cos(\t)},{sqrt(.75)*sin(\t)},0)
     --({sqrt(.75)*cos(\t)},{sqrt(.75)*sin(\t)},.5);
  \fill[Ember] ({sqrt(.75)*cos(\t)},{sqrt(.75)*sin(\t)},.5) circle (1.55pt);
 }
 \draw[->,very thick,Ember] (0,0,0)--({sqrt(.75)},0,.5) node[right] {$k_T$};
 \draw[->,very thick,Ocean] (0,0,0)--({sqrt(.75)},0,0) node[below] {$p_T$};
 \draw[Pine,thick] ({sqrt(.75)},0,0)--({sqrt(.75)},0,.5) node[midway,right] {$\delta$};
\end{scope}
\begin{scope}[shift={(5.1,-.25)}]
 \draw[->,Ink] (-.45,0)--(5.9,0);
 \draw[->,Ink] (-.45,0)--(-.45,2.85) node[above right] {mean squared component};
 \foreach \xx/\lab in {0.2/x,2.1/y}{
  \filldraw[draw=Ocean,fill=Ocean!15,thick] (\xx,0) rectangle ++(1.18,2.25);
  \node at (\xx+.59,1.2) {$3/8$};
  \node[below] at (\xx+.59,0) {$\lab$};
 }
 \filldraw[draw=Ember,fill=Ember!18,thick] (4,0) rectangle ++(1.18,1.5);
 \node at (4.59,.78) {$1/4$};
 \node[below] at (4.59,0) {$z$};
\end{scope}
\end{tikzpicture}
\captionof{figure}{One turn with \(N=1\) and \(T=12\). Each orange point
lies exactly \(1/2\) above its blue projection. The bars show the diagonal
entries of the second moment. The vanishing cross terms make the shortest
bar the direction to discard.}
\label{fig:rot-pca}
\end{plate}

For either \(\omega=h\) or \(\omega=2h\), we have \(0<\omega<2\pi\)
and \(T\omega\) is a multiple of \(2\pi\). To see why both harmonics
cancel, telescope the identities
\[
\begin{aligned}
 2\sin(\omega/2)\cos(j\omega)
 &=\sin((j+\tfrac12)\omega)-\sin((j-\tfrac12)\omega),\\
 2\sin(\omega/2)\sin(j\omega)
 &=\cos((j-\tfrac12)\omega)-\cos((j+\tfrac12)\omega).
\end{aligned}
\]
Each sum over \(1\le j\le T\) vanishes, and the common factor is positive.
The first harmonic eliminates the cross terms with \(e_3\).
The second gives zero mean for \(\sin\theta_j\cos\theta_j\) and equal
means \(1/2\) for the two squared trigonometric functions.
This proves the claimed second moment.

A plane through the origin with unit normal \(u\) discards the mean energy
\[
 \frac1T\sum_j (k_j^\top u)^2
  =\delta^2+(s^2/2-\delta^2)(u_1^2+u_2^2).
\]
Since \(0<\delta\le1/2\), the coefficient of \(u_1^2+u_2^2\) is strictly
positive. Only the normals \(\pm e_3\) attain equality. This is the
rank-two principal component criterion for the uncentered keys.

\subsection{Following the state in a moving plane}

For any vector \(p\) of norm at most one,
\[
 \|z-p(p^\top z)\|^2
 =\|z\|^2-(2-\|p\|^2)(p^\top z)^2.
\]
Both trajectories therefore stay inside the unit ball.
Since \(k_j\) is a unit vector, \(x_j\) lies in \(k_j^\perp\). The initial
state has the same property at \(\theta_0=0\).
Choose the following unit vector to complete \(m(\theta)\) to an
orthonormal basis of that plane. We take
\[
 g(\theta)=\delta n(\theta)-s e_3.
\]
Indeed, \(g^\top k=\delta s-s\delta=0\). Write
\[
 x_j=u_j m(\theta_j)+v_j g(\theta_j).
\]
Its radial component is \(\delta v_j\). This factor explains why the
internal rotation will proceed more slowly than the key.

\begin{plate}
\begin{tikzpicture}[>=Stealth,font=\small]
 \begin{scope}[scale=2.0]
  \draw[->,Ink] (-.5,0)--(1.55,0) node[right] {$n(\theta)$};
  \draw[->,Ink] (0,-1.12)--(0,1.05) node[above] {$e_3$};
  \draw[->,very thick,Ember] (0,0)--(.8660254,.5) node[above right] {$k$};
  \draw[->,very thick,Ocean] (0,0)--(.5,-.8660254) node[right] {$g$};
  \draw[Pine,thick,dashed] (.5,-.8660254)--(.5,0);
  \draw[Pine,very thick] (0,0)--(.5,0) node[midway,below] {$\delta$};
  \draw[Ink] (.103923,.06)--(.163923,-.043923)--(.06,-.103923);
  \node[anchor=north] at (.4,-1.23) {radial cross section};
 \end{scope}
 \begin{scope}[shift={(8,0)},scale=1.88]
  \draw[->,Ink] (-1.32,0)--(1.34,0) node[right] {$u$};
  \draw[->,Ink] (0,-.37)--(0,1.26) node[right] {$v$};
  \draw[Ocean,very thick,->] (1,0) arc[start angle=0,end angle=179,radius=1];
  \foreach \t in {0,45,90,135,180}{
   \draw[Ocean,dashed] (0,0)--(\t:1);
   \fill[Ocean] (\t:1) circle (1.45pt);
  }
  \node[right] at (1,-.19) {$+q$};
  \node[left] at (-1,-.19) {$-q$};
  \draw[->,Pine,thick] (.4,0) arc[start angle=0,end angle=45,radius=.4];
  \node[Pine] at (.65,.24) {$j\delta h$};
  \node at (0,-.78) {ideal coefficients};
  \node at (0,-1.13) {$T\delta h=\pi$};
 \end{scope}
\end{tikzpicture}
\captionof{figure}{Left, \(g\) has radial projection \(\delta n\).
Right, the comparison motion in the \((m,g)\) frame makes half a turn
while the key completes \(N\) turns. The dots mark quarter intervals of
the ideal path. Only at the endpoints do the labels \(\pm q\) refer to
the original fixed query.}
\label{fig:rot-frame}
\end{plate}

At step \(j+1\) the erasure subtracts a multiple of the new key.
It leaves inner products with the new \(m\) and \(g\) unchanged.
We can therefore compute the new coefficients directly from the old
vector. The identities
\[
 m(\theta+h)=\cos h\,m(\theta)-\sin h\,n(\theta),\qquad
 n(\theta+h)=\sin h\,m(\theta)+\cos h\,n(\theta)
\]
give, with \(u=u_j\), \(v=v_j\),
\begin{equation}\label{eq:rot-frame}
 \begin{aligned}
 u_{j+1}&=\cos h\,u-\delta\sin h\,v,\\
 v_{j+1}&=\delta\sin h\,u+[1-\delta^2(1-\cos h)]v.
 \end{aligned}
\end{equation}
The diagonal entries differ from one by order \(h^2\), and the
off-diagonal entries start with \(\pm\delta h\). This suggests comparing
one step with rotation through \(\varphi=\delta h\).

\subsection{A scalar estimate for the accumulated turn}

For \(0<h\le2\), the three discrepancies in~\eqref{eq:rot-frame} satisfy
\begin{equation}\label{eq:rot-local}
\begin{aligned}
 |\cos h-\cos\varphi|&\le h^2/2,\\
 |1-\delta^2(1-\cos h)-\cos\varphi|&\le h^2/8,\\
 |\delta\sin h-\sin\varphi|&\le h^2/6.
\end{aligned}
\end{equation}
For the first two inequalities, \(0\le1-\cos t\le t^2/2\) puts both
terms being compared in the same interval ending at one. The second
interval has length \(\delta^2 h^2/2\le h^2/8\).
For the third inequality, \(0\le t-\sin t\le t^3/6\) for \(t\ge0\),
by integrating the cosine bound. Both sine terms lie below \(\varphi\),
with deficits bounded respectively by \(\delta h^3/6\) and
\(\varphi^3/6\). Neither exceeds \(h^2/6\), since \(\delta h\le1\)
and \(\varphi\le h\).

To compare the final answers, it suffices to follow a scalar projection.
For any angle \(a\), define
\[
 B_j(a)=u_j\cos a+v_j\sin a .
\]
An exact rotation by \(\varphi\) would give \(B_{j+1}(a)=B_j(a-\varphi)\).
In the actual update, \(|u_j|,|v_j|\le1\). Each coefficient discrepancy
in~\eqref{eq:rot-local} is multiplied by a component and a sine or cosine
of absolute value at most one. The off-diagonal discrepancy occurs twice,
so their combined contribution is at most
\[
 h^2\left(\frac12+\frac18+\frac26\right)\le h^2.
\]
In particular, \(B_{j+1}(a)\ge B_j(a-\varphi)-h^2\).
Starting with \(B_0(a)=\cos a\) and applying this inequality successively
yields
\[
 B_j(a)\ge\cos(a-j\varphi)-jh^2 .
\]
Now \(T\varphi=\pi\) and \(m(Th)=m(0)=q\). Taking \(a=\pi\) gives
\(B_T(\pi)=-u_T=-q^\top x_T\), whence
\begin{equation}\label{eq:rot-full}
 q^\top x_T\le -1+Th^2 .
\end{equation}

\subsection{How much of the tangential component survives?}

Write \(y_j=t_j m(\theta_j)+b_j n(\theta_j)\), with \(t_0=1\) and
\(b_0=0\). In the new frame, the update leaves the tangential component
alone and multiplies the radial one by \(1-s^2=\delta^2\). Hence
\[
 \begin{aligned}
 t_{j+1}&=\cos h\,t_j-\sin h\, b_j,\\
 b_{j+1}&=\delta^2(\sin h\,t_j+\cos h\, b_j).
 \end{aligned}
\]
Since \(|t_j|\le1\), induction gives \(|b_j|\le h/2\). Indeed,
\[
 |b_{j+1}|\le\tfrac14(h+h/2)\le h/2 .
\]
The small radial component can affect the next tangential component only
through another factor of \(\sin h\). Thus
\[
 t_{j+1}-t_j\ge -(1-\cos h)|t_j|-|\sin h|\,|b_j|
 \ge-h^2 .
\]
At the end of the sweep, \(q^\top y_T=t_T\ge1-Th^2\).

\begin{proof}[Conclusion of Theorem~\ref{thm:rotation}]
For \(h\le2\), subtract~\eqref{eq:rot-full} from the projected lower bound.
For \(h>2\), both answers are in \([-1,1]\), and \(2-2Th^2\le-2\).
In either case
\[
 q^\top(y_T-x_T)\ge 2-2Th^2
       =2-\frac{2\pi^2}{T\delta^2},
\]
since \(T\delta h=\pi\). The second moment calculation established the
remaining assertions.
\end{proof}

For \(0<\varepsilon<1\), taking \(T\ge2\pi^2/(\varepsilon\delta^2)\)
makes the signed gap at least \(2-\varepsilon\). The discarded energy per
key tends to zero as \(N\) grows. The comparison concerns the principal
plane of the erasure keys. A plane fitted to the evolving states would
solve a different approximation problem.

\section{How soon can discarded information return?}
\label{sec:erasure}

Consider two erasures in the plane. Keep the first axis, start at
\(x_0=y_0=e_1\), and erase twice along \(k=(\sqrt{3}/2,1/2)\).
After the first erasure, \(x_1=(1/4,-\sqrt{3}/4)\) and \(y_1=(1/4,0)\).
Both systems answer \(1/4\) at \(q=e_1\). The second erasure leaves
\(x_1\) fixed because \(k^\top x_1=0\). The projected system has lost
the term that produces this cancellation. Its answer falls to \(1/16\).

\begin{plate}
\begin{tikzpicture}[x=4.35cm,y=4.35cm]
\foreach \i/\title in {0/{First erasure},1.7/{Second erasure}}{
 \begin{scope}[shift={(\i,0)}]
 \node[tag,anchor=west] at (-.11,.36) {\title};
 \draw[->,Ink] (-.08,0)--(1.19,0) node[right] {$q$};
 \draw[->,Slate] (0,-.52)--(0,.24);
 \draw[guide,dashed] (0,0)--(.39,-.675);
 \draw[->,Pine,thick] (0,0)--(.42,.2425) node[right] {$k$};
 \draw[Ocean,very thick,->] (0,0)--(.25,-.433);
 \fill[Ocean] (.25,-.433) circle (1.5pt);
 \end{scope}}
\draw[Ember,dashed,thick,->] (1,0)--(.25,-.433)
 node[pos=.39,below right] {$-k(k^\top x_0)$};
\draw[Rose,thick,densely dotted] (.25,0)--(.25,-.433)
 node[midway,left] {$z_1$};
\fill[Ink] (1,0) circle (1.5pt) node[above] {$x_0$};
\fill[Ember] (.25,0) rectangle ++(.025,.025);
\node[above right,Ember] at (.25,0) {$y_1$};
\node[below right,Ocean] at (.25,-.433) {$x_1$};
\draw[Rose,thick,densely dotted] (1.95,0)--(1.95,-.433);
\draw[Ember,very thick,->] (1.95,0)--(1.7625,0);
\fill[Ember] (1.75,-.0125) rectangle ++(.025,.025);
\node[below left,Ember] at (1.7025,-.015) {$y_2$};
\node[below right,Ocean] at (1.95,-.433) {$x_2=x_1$};
\draw[Rose,thick,{Bar}-{Bar}] (1.7625,.195)--(1.95,.195)
 node[midway,above] {$3/16$};
\end{tikzpicture}
\captionof{figure}{The full state (disk) stops on the line perpendicular
to the key. The projected state (square) moves again. Only the second
step exposes the missing vertical component to a horizontal query.}
\label{fig:hist-two}
\end{plate}

Let \(P\) be any orthogonal projection on a real inner product space.
Write \(p_j=Pk_j\), \(r_j=k_j-p_j\) for a sequence of unit keys.
We keep \(p_j\) at its actual length. For \(0\le\beta_j\le1\), set
\[
 x_j=x_{j-1}-\beta_j k_j(k_j^\top x_{j-1}),\qquad
 y_j=y_{j-1}-\beta_j p_j(p_j^\top y_{j-1}).
\]
Here and below \(u^\top x\) denotes the real inner product.

\begin{theorem}[Erasure bound]\label{thm:hist-erase}
Suppose \(x_0=y_0\) and \(q\) belong to the image of \(P\), with
\(\|x_0\|,\|q\|\le1\). Put \(d_j=\beta_j\|r_j\|^2/(2-\beta_j)\).
For every length \(T\),
\[
 |q^\top(x_T-y_T)|\le\|Px_T-y_T\|
 \le\min\left\{2,\ \sqrt{\sum_{1\le i<j\le T}d_i d_j}\right\}.
\]
\end{theorem}

\leanlabel{History.erasure in Memory/Hist.lean}
\begin{Verbatim}
theorem erasure (x q : E) (hx : R.P x = x) (hn : ‖x‖ ≤ 1)
    (hq : R.P q = q) (hqn : ‖q‖ ≤ 1) (s : List (Erase E)) :
    let u := eraseRun id x s
    let y := eraseRun R.P x s
    |⟪q,u-y⟫| ≤ ‖R.P u-y‖ ∧ ‖R.P u-y‖ ≤ min 2 (Real.sqrt (pairs R s)) := by
\end{Verbatim}
The structure \texttt{R} stores the linear projection, idempotence and
self-adjointness. Each \texttt{Erase} stores the unit key and the admissible
coefficient. Lists put the most recent step first, so removing the head
recovers the preceding state.

\subsection{One estimate for both passes through the projection}

We shall also need a nonzero write \(v\). For a key \(u\) with \(\|u\|\le1\)
and \(0\le\beta\le1\), let \(D_u(x,v)=x+\beta u(v-u^\top x)\).
Write \(\lambda=u^\top x\). Expanding the squared norm gives
\begin{equation}\label{eq:hist-energy}
 \|D_u(x,v)\|^2-\|x\|^2
 =\beta(v^2-\lambda^2)
   -\beta(1-\beta\|u\|^2)(v-\lambda)^2 .
\end{equation}
To bound the response to an unknown state, replace \(\|u\|^2\) by \(1\)
on the right and complete the square in \(\lambda\). This gives
\begin{equation}\label{eq:hist-response}
 \|D_u(x,v)\|^2-\|x\|^2
 \le \frac{\beta}{2-\beta}
 \left[v^2-\big((2-\beta)\lambda-(1-\beta)v\big)^2\right]
 \le \frac{\beta v^2}{2-\beta}.
\end{equation}
In particular, erasure contracts the norm. For unit \(u\) and \(v=0\)
the exact energy loss is \(\beta(2-\beta)\lambda^2\).

\begin{proof}[Proof of Theorem~\ref{thm:hist-erase}]
Split the discrepancy into a discarded component \(z_j=(I-P)x_j\)
and a visible error \(e_j=Px_j-y_j\). Both start at zero.
At step \(i\), the increment of \(z\) is
\(-\beta_i r_i(k_i^\top x_{i-1})\). Its squared norm is exactly
\(d_i\) times the energy lost by \(x\). The triangle inequality and
Cauchy--Schwarz therefore give
\[
 \|z_{j-1}\|^2\le
 \left(\sum_{i<j}d_i\right)
 \left(\|x_0\|^2-\|x_{j-1}\|^2\right)
 \le\sum_{i<j}d_i .
\]
The projected update keeps \(y_j\) in the image of \(P\). Subtract the
two visible updates and use
\(k_j^\top x_{j-1}=p_j^\top Px_{j-1}+r_j^\top z_{j-1}\).
The contribution of \(z\) enters just like a scalar write,
\[
 e_j=D_{p_j}(e_{j-1},-r_j^\top z_{j-1})
 \qquad(\beta=\beta_j).
\]
Applying~\eqref{eq:hist-response} yields
\(\|e_j\|^2-\|e_{j-1}\|^2\le d_j\|z_{j-1}\|^2\).
Summation gives the pair bound. Contractivity gives
\(\|e_T\|\le\|x_T\|+\|y_T\|\le2\), and \(Pq=q\) gives
\(|q^\top(x_T-y_T)|=|q^\top e_T|\le\|e_T\|\).
\end{proof}

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\node[tag] at (3,1.05) {One path from step $i$ to step $j$};
\draw[Ocean,thick,->] (0,.45)--(6.3,.45) node[right] {$Px$};
\draw[Rose,thick,dashed,->] (0,-.85)--(6.3,-.85) node[right] {$z$};
\draw[Ember,very thick,->] (1,.45)--(1,-.85) node[midway,left] {$r_i$};
\draw[Rose,very thick,->] (1,-.85)--(5,-.85);
\draw[Ember,very thick,->] (5,-.85)--(5,.45) node[midway,right] {$r_j$};
\node[below] at (1,-.9) {leave at $i$};
\node[below] at (5,-.9) {return at $j$};
\begin{scope}[shift={(9.1,.52)},x=.51cm,y=-.51cm]
\foreach \j in {1,...,5}{
 \node[above,font=\footnotesize] at (\j,0) {$\j$};
 \node[left,font=\footnotesize] at (.38,\j-.5) {$\j$};
 \foreach \i in {1,...,5}{
  \ifnum\i<\j \fill[Ocean!25] (\i-.47,\j-.97) rectangle ++(.94,.94);\fi
  \ifnum\i=\j \draw[Slate] (\i-.25,\j-.75)--++(.5,.5);\fi}}
\fill[Ember] (1.53,4.03) rectangle ++(.94,.94);
\draw[Ember,->] (2.55,4.5)--(5.9,4.5) node[right] {$d_2d_5$};
\node[tag,anchor=west] at (5.8,.6) {column $i$};
\node[tag,anchor=west] at (5.8,1.6) {row $j$};
\end{scope}
\end{tikzpicture}
\captionof{figure}{Only ordered pairs \(i<j\) contribute. Each filled
cell in row \(j\) accounts for a possible earlier departure. The marked
diagonal records the exact cancellation of the current write.}
\end{plate}

If every \(\|r_j\|\le\delta\), then \(d_j\le\delta^2\) and the pair bound
is at most \(\delta^2\sqrt{T(T-1)/2}\). Together with
Theorem~\ref{thm:rotation}, this identifies the order \(\delta^{-2}\)
of the time needed for a fixed positive gap along the rotating family.
A query outside the retained space could read \(z_1\) directly and
would lose one factor of \(\delta\).

\section{How much error can repeated writes sustain?}
\label{sec:history}

Start both states at zero. At step \(j\) retain a fraction \(\alpha_j\)
of the old state, then write a scalar \(v_j\). Use the gated delta rule
\cite[Eq.~(10)]{yang} and its projected version~\cite[Sec.~3.3]{spare}.
With the same keys and projection as before the two updates are
\begin{equation}\label{eq:hist-write}
\begin{aligned}
 x_j&=\alpha_j x_{j-1}
       +\beta_j k_j(v_j-\alpha_j k_j^\top x_{j-1}),\\
 y_j&=\alpha_j y_{j-1}
       +\beta_j p_j(v_j-\alpha_j p_j^\top y_{j-1}).
\end{aligned}
\end{equation}
Assume \(|v_j|\le1\), \(0\le\beta_j\le1\), \(0\le\alpha_j\le a\le1\)
and \(\|r_j\|\le\delta\) with \(\delta\ge0\). The natural range is
\(0\le\delta\le1\), since the full keys have norm one.
A unit query \(q\) lies in the image of \(P\). The last write adds
exactly the same visible vector \(\beta_Tp_Tv_T\) in both systems.
Thus only the preceding \(T-1\) steps can feed the discrepancy.

For \(T\ge2\), define the effective length and the error scale by
\[
 L=\begin{cases}
 \min\{T-1,1/(1-a)\},&a<1,\\
 T-1,&a=1,
 \end{cases}
 \qquad F=a\sqrt L\,\min\{1,L\delta^2\}.
\]
\begin{theorem}[Worst error with replenishment]\label{thm:history}
Let \(E\) be the supremum of \(|q^\top(x_T-y_T)|\) over all admissible
inputs, queries, projections and finite dimensions. Then
\[
                         F/8192\le E\le 2F .
\]
The upper bound holds in every real inner product space. The lower bound
uses a plane in three dimensions, \(\alpha_j=a\), \(\beta_j=1/2\), two
alternating keys and values in \(\{0,1\}\). For \(T=0,1\) the error is zero.
\end{theorem}

\leanlabel{History.worst in Memory/Worst.lean}
\begin{Verbatim}[fontsize=\small]
theorem worst (a δ : ℝ) (ha : 0 ≤ a) (ha' : a ≤ 1) (hd : 0 ≤ δ) (T : ℕ)
    (hT : 2 ≤ T) :
    scale a δ (T-1) / 8192 ≤ sSup (errors a δ T) ∧
      sSup (errors a δ T) ≤ 2 * scale a δ (T-1) := by
\end{Verbatim}

\begin{plate}
\begin{tikzpicture}
\begin{scope}[x=.87cm,y=2.1cm]
 \fill[Ocean!7] (0,0) rectangle (3,1.12);
 \fill[Pine!7] (3,0) rectangle (6,1.12);
 \draw[->,Ink] (0,0)--(6.4,0) node[right] {$L\delta^2$};
 \draw[->,Ink] (0,0)--(0,1.32) node[above] {$F/(a\sqrt L)$};
 \draw[guide,dashed] (3,0)--(3,1)--(0,1);
 \draw[Ocean,very thick] (0,0)--(3,1);
 \draw[Pine,very thick] (3,1)--(6,1);
 \fill[Pine] (3,1) circle (2pt);
 \node[below] at (3,0) {$1$};
 \node[left] at (0,1) {$1$};
 \node[Ocean] at (1.95,.21) {$L\delta^2$};
 \node[Pine] at (4.5,.56) {saturation};
\end{scope}
\begin{scope}[shift={(8.2,0)},x=.52cm,y=2.1cm]
 \node[tag] at (5,1.32) {Retained weights for $a=3/4$};
 \foreach \j in {0,...,10}{
   \fill[Ocean!60] (\j,0) rectangle ++(.62,{.75^\j});
 }
 \draw[->,Ink] (-.4,0)--(11.6,0);
 \foreach \j in {0,3,6,9}{\node[below] at (\j+.31,0) {$\j$};}
 \node[anchor=west] at (3,.86) {$1+a+a^2+\cdots=4$};
 \node[anchor=west,Slate] at (5.2,.39) {age in steps};
\end{scope}
\end{tikzpicture}
\captionof{figure}{Left, the error scale divided by \(a\sqrt L\) for
\(a>0\). Right, the first eleven terms of the geometric bound on the
influence of past writes. With \(a=3/4\), the effective length stops
growing at \(L=4\). The transition then occurs at \(\delta=1/2\).}
\label{fig:hist-scale}
\end{plate}

\leanlabel{History.history\_upper in Memory/HistWrite.lean}
\begin{Verbatim}
theorem history_upper (ha0 : 0 ≤ a) (ha : a ≤ 1) (q : E) (hq : R.P q = q)
    (hqn : ‖q‖ ≤ 1) (s : List (Write R a δ)) :
    |⟪q,run id s-run R.P s⟫| ≤ 2 * scale a δ (s.length-1) := by
\end{Verbatim}
Each \texttt{Write R a δ} enforces the input bounds. The ambient space is
\texttt{E}. The two calls \texttt{run id} and \texttt{run R.P} use \(k_j\)
and \(p_j\), respectively.

\subsection{The upper bound from a weighted energy estimate}

Scalar forgetting acts on every earlier write by the same factor.
This remains true when consecutive erasure operators fail to commute.
For example, if \(X_{i:T}\) denotes the state obtained from zero on
steps \(i,\ldots,T\) with all retention factors set to one, then
\[
 x_3=(1-\alpha_3)X_{3:3}
      +\alpha_3(1-\alpha_2)X_{2:3}+\alpha_3\alpha_2 X_{1:3}.
\]
Indeed the affine map \(D_u\) satisfies
\(D_u(\alpha x,v)=(1-\alpha)D_u(0,v)+\alpha D_u(x,v)\).
Iterating this identity gives a convex combination for any length.
For \(T\ge1\), put \(w_0=1\), \(w_j=\alpha_T\cdots\alpha_{T-j+1}\)
for \(1\le j<T\), and \(w_T=0\). The suffix of length \(j\) receives weight
\(w_{j-1}-w_j\). The same identity holds for the projected state.
The Lean theorem \texttt{History.mixture} verifies this recursion
against every affine scalar readout.

To retain the dependence between the energy spent on earlier writes
and the energy still present, we work directly with the states.
Let \(m_0=0\) and \(m_j=1+\alpha_jm_{j-1}\).
Thus \(m_j\) is the sum of the retained weights of the first \(j\)
writes at time \(j\). The geometric series gives \(m_j\le L\)
whenever \(j\le T-1\).

\begin{lemma}[State and discarded component]\label{lem:hist-leak}
For every \(j\), with \(z_j=(I-P)x_j\),
\[
 \|x_j\|^2,\ \|y_j\|^2\le m_j,\qquad
 \|z_j\|^2\le m_j\delta^2\big(4m_j-2\|x_j\|^2\big).
\]
\end{lemma}
\begin{proof}
Use unprimed variables before a step and primes after it. Put \(u=\alpha x\),
\(\lambda=k^\top u\), \(c=\beta(v-\lambda)\), so \(x'=u+ck\).
Equation~\eqref{eq:hist-energy} gives
\(\|x'\|^2\le\alpha^2\|x\|^2+1\le\alpha m+1=m'\)
by induction. The same proof applies to \(y\).
The new contribution \(cr\) to the discarded part has norm at most
\(|c|\delta\). To pay for this increment, use
\(c^2\le2\beta(v^2+\lambda^2)\) in~\eqref{eq:hist-energy}.
The terms in \(\lambda^2\) cancel, giving
\[
       \|x'\|^2+c^2/2\le\|u\|^2+2 .
\]
Consequently \(B=4m-2\|x\|^2\) is nonnegative and
\(B'\ge\alpha B+c^2\), since \(\alpha^2\le\alpha\).
Assume \(\|z\|^2\le m\delta^2 B\), true initially at zero.
As \(z'=\alpha z+cr\), Cauchy--Schwarz in two coordinates gives
\[
 \|z'\|^2
 \le\delta^2\big(\sqrt{\alpha m}\sqrt{\alpha B}+|c|\big)^2
 \le\delta^2(\alpha m+1)(\alpha B+c^2)
 \le\delta^2 m' B'.\qedhere
\]
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{thm:history}]
As in the erasure calculation, the common visible part of the write
cancels. Now both old components first acquire a factor \(\alpha\).
Equation~\eqref{eq:hist-response} gives
\begin{equation}\label{eq:hist-rec}
 \|e'\|^2\le\alpha^2\big(\|e\|^2+\delta^2\|z\|^2\big),
 \qquad e=Px-y .
\end{equation}
This suggests tracking the expression in parentheses. On all prefixes
of length at most \(T-1\), we claim
\[
 \|e_j\|^2+\delta^2\|z_j\|^2\le 4\delta^4 L^2 m_j .
\]
It starts at zero. At the next step, the first term costs at most
\(4\delta^4 L^2\alpha^2m\) by~\eqref{eq:hist-rec}. The second costs at
most \(4\delta^4 L^2\) by Lemma~\ref{lem:hist-leak} and \(m'\le L\).
Their sum fits the claim because \(1+\alpha^2m\le m'\).
Apply~\eqref{eq:hist-rec} once more at the final step. This time we only
need the visible error, so
\[
                 \|e_T\|\le 2a\delta^2 L^{3/2}.
\]
For large \(L\delta^2\), cancel the final visible write first.
The remaining terms are projections or erasures of the old states,
each scaled by \(\alpha_T\). Hence
\(\|e_T\|\le a(\|x_{T-1}\|+\|y_{T-1}\|)\le2a\sqrt L\).
Taking the smaller bound and reading with \(q\) proves the assertion.
\end{proof}

\subsection{Two keys suffice for the lower bound}

The upper bound suggests three design choices. Use about \(L\) writes
so that forgetting leaves a substantial part of their combined effect.
Give every key the same small components along the query and the
discarded direction. Alternate the remaining, large coordinate so that
repeated corrections along it do not stop the buildup along the query.

Set \(n=\lfloor L\rfloor\ge1\), and take the nonnegative square roots
\begin{equation}\label{eq:hist-parameters}
 \eta^2=\frac{1}{8n},\qquad
 \rho^2=\min\{\delta^2,1/(8n)\},\qquad
 b^2=1-\eta^2-\rho^2.
\end{equation}
Keep the \(xy\)-plane and query \(q=e_2\). Use \(\alpha_j=a\) and
\(\beta_j=1/2\) throughout. Set the first \(T-n-1\) values to zero and
the final \(n+1\) to one. Number these last steps from \(j=1\), and take
\(k_j=((-1)^j b,\eta,\rho)\). Continue the alternating pattern backwards
through the zero prefix, which leaves both states at zero.

\begin{plate}
\begin{tikzpicture}
\begin{scope}[x={(2.28cm,0cm)},y={(.82cm,1.7cm)},z={(0cm,2.9cm)}]
 \fill[Ocean!7] (-1.22,-.32,0)--(1.22,-.32,0)--(1.22,.95,0)--(-1.22,.95,0)--cycle;
 \draw[->,Ink] (-1.18,0,0)--(1.35,0,0) node[right] {$e_1$};
 \draw[->,Pine] (0,-.25,0)--(0,1.19,0) node[above] {$q=e_2$};
 \draw[->,Slate] (0,0,0)--(0,0,.89) node[above] {$e_3$};
 \foreach \x/\i in {-1/1,1/2}{
   \draw[Ember,thick,dashed,->] (0,0,0)--(\x*.84,.37,0);
   \draw[Rose,thick,densely dotted] (\x*.84,.37,0)--(\x*.84,.37,.36)
      node[midway,right] {$\rho$};
   \draw[Ocean,very thick,->] (0,0,0)--(\x*.84,.37,.36)
      node[above] {$k_{\i}$};
   \fill[Ember] (\x*.84,.37,0) circle (1.5pt);
 }
 \draw[guide,dashed] (-.84,.37,0)--(.84,.37,0);
 \node[below] at (0,-.36,0) {same query and discarded components};
\end{scope}
\begin{scope}[shift={(6.5,0)},x=.78cm,y=1cm]
 \node[tag] at (3,2.56) {Example: $T=7$, $n=4$};
 \foreach \j in {0,...,6}{
   \ifnum\j<2
    \draw[Slate,fill=Mist] (\j-.37,1.27) rectangle ++(.74,.64);
    \node at (\j,1.59) {$0$};
   \else
    \draw[Pine,fill=Pine!10] (\j-.37,1.27) rectangle ++(.74,.64);
    \node at (\j,1.59) {$1$};
   \fi
   \ifodd\j \node[Ocean] at (\j,.83) {$+b$};
   \else \node[Ocean] at (\j,.83) {$-b$};\fi
 }
 \draw[->,Ink] (-.5,.34)--(6.75,.34);
 \draw[decorate,decoration={brace,mirror,amplitude=4pt},Pine,thick]
    (1.65,.17)--(6.35,.17) node[midway,below=5pt] {$n+1$ active writes};
 \node[anchor=east] at (-.55,1.59) {$v$};
 \node[anchor=east] at (-.55,.83) {$k^\top e_1$};
\end{scope}
\end{tikzpicture}
\captionof{figure}{The full keys (solid) differ only in their first
coordinate. Projection removes the dotted segment from each. The zero
prefix lets us use exactly the desired number of active writes at any
horizon.}
\label{fig:hist-keys}
\end{plate}

\begin{minipage}{\linewidth}
\leanlabel{History.history\_lower in Memory/HistLower.lean}
\begin{Verbatim}
theorem history_lower (ha : 0 ≤ a) (ha' : a ≤ 1) (hd : 0 ≤ δ) (T : ℕ) (hT : 2 ≤ T) :
    ∃ (p : Params a δ) (m n : ℕ),
      (word p m (n+1)).length = T ∧
      scale a δ (T-1) / 8192 ≤
        |⟪query,run id (word p m (n+1))-run plane.P (word p m (n+1))⟫| := by
\end{Verbatim}
\end{minipage}

Here \texttt{p} packages \(b,\eta,\rho\) and their constraints.
The functions \texttt{word}, \texttt{query} and \texttt{plane} in
\texttt{Memory/HistThree.lean} specify the input, the second coordinate
and the projection. The proof even allows \(\delta>1\), when the
residual constraint becomes redundant.

\subsection{Why the responses add with one sign}

The last two coordinates receive increments in a fixed ratio.
Factor out that direction and absorb the alternating sign in the first
coordinate. For \(r=\rho\) in the full system and \(r=0\) in the
projected one, represent the state after step \(j\) by
\[
       \big((-1)^j b U,\ \eta H,\ rH\big).
\]
Let \(B=b^2\) and \(s=\eta^2+r^2\). The next key reads \(-BU+sH\)
before forgetting. Inserting this expression in~\eqref{eq:hist-write}
gives a constant two-dimensional recurrence,
\[
 \binom{U'}{H'}=a A_s\binom{U}{H}+v w,\qquad
 A_s=\begin{pmatrix}
      -(1-B/2)&-s/2\\ B/2&1-s/2
     \end{pmatrix},
 \qquad w=\binom{1/2}{1/2}.
\]
The two systems now differ only in \(s\). Define the impulse response
\(h_j(s)=(0,1)A_s^j w\), the second coordinate after a unit write and
\(j\) further steps with zero inputs and no scalar forgetting.
In the actual history this contribution is multiplied by \(a^j\).
Linearity therefore gives
\begin{equation}\label{eq:hist-gap}
 q^\top(y_T-x_T)=
 \eta\sum_{j=0}^{n}a^j\big[h_j(\eta^2)-h_j(\eta^2+\rho^2)\big].
\end{equation}

\begin{lemma}[Impulse comparison]\label{lem:hist-impulse}
If \(0\le B\le1\), \(s,t\ge0\) and \(j(s+t)\le1/4\), then
\[
            h_j(s)-h_j(s+t)\ge tj/16 .
\]
\end{lemma}
\begin{proof}
The perturbation \(A_s-A_{s+t}=t w(0,1)\) reads the second
coordinate and reinjects it as a fresh write. Replace one matrix at
a time in \(A_s^j-A_{s+t}^j\). Placing the changed factor after
\(i\) steps yields
\begin{equation}\label{eq:hist-conv}
 h_j(s)-h_j(s+t)
  =t\sum_{i=0}^{j-1} h_{j-1-i}(s)\,h_i(s+t).
\end{equation}
The empty sum is zero. All indices on the right are smaller than \(j\),
which lets us prove positivity before using the identity for the gap.

\begin{plate}
\begin{tikzpicture}[x=1.15cm,y=.58cm]
 \foreach \i in {0,...,3}{
   \node[left,Slate] at (-.35,-\i) {$i=\i$};
   \foreach \j in {0,...,3}{
     \ifnum\j<\i
       \draw[Ocean,fill=Ocean!9,rounded corners=2pt] (\j*1.55-.3,-\i-.37) rectangle ++(1.22,.74);
       \node[Ocean] at (\j*1.55+.31,-\i) {$A_{s+t}$};
     \else
       \ifnum\j=\i
         \draw[Ember,fill=Ember!12,thick] (\j*1.55-.30,-\i-.37) rectangle ++(1.22,.74);
         \node[Ember] at (\j*1.55+.31,-\i) {$t w(0,1)$};
       \else
         \draw[Pine,dashed,fill=Pine!6] (\j*1.55-.3,-\i-.37) rectangle ++(1.22,.74);
         \node[Pine] at (\j*1.55+.31,-\i) {$A_s$};
       \fi
     \fi
   }
   \pgfmathtruncatemacro{\rest}{3-\i}
   \node[anchor=west] at (6.25,-\i) {$t\,h_{\rest}(s)\,h_{\i}(s+t)$};
 }
 \draw[->,Slate] (-.3,.79)--(5.65,.79) node[midway,above] {order of application};
 \node[tag] at (7.85,.84) {contribution};
\end{tikzpicture}
\captionof{figure}{For \(j=4\) there are four places to change a
factor. Each orange box converts the response on its left into the
initial amplitude for the steps on its right. This gives a product
of two shorter responses.}
\end{plate}

First put \(s=0\). With \(c=1-B/2\in[1/2,1]\), the first coordinate
of \(A_0^j w\) is \((-c)^j/2\). Summing its contribution to the second
coordinate gives
\[
 h_j(0)=\tfrac12+\tfrac{B}{4}\frac{1-(-c)^j}{1+c},
 \qquad \tfrac12\le h_j(0)\le1.
\]
For any \(u\ge0\) with \(ju\le1/4\), we claim
\(1/4\le h_j(u)\le1\). This holds at \(j=0\). Apply
\eqref{eq:hist-conv} to \(0,u\). By induction each product is between
zero and one, so \(0\le h_j(0)-h_j(u)\le ju\le1/4\).
This proves the claim. Now apply~\eqref{eq:hist-conv} to \(s,s+t\)
as written. Every product is at least \(1/16\), as required.
\end{proof}

\leanlabel{History.impulse\_gap in Memory/HistImpulse.lean}
\begin{Verbatim}
theorem impulse_gap {B s t : ℝ} (hB : 0 ≤ B) (hB' : B ≤ 1) (hs : 0 ≤ s)
    (ht : 0 ≤ t) (n : ℕ) (hn : (s+t)*n ≤ 1/4) :
    t*n/16 ≤ H B s n - H B (s+t) n := by
\end{Verbatim}

\begin{proof}[Lower bound in Theorem~\ref{thm:history}]
Our choice of \(\eta,\rho\) ensures \(n(\eta^2+\rho^2)\le1/4\).
By Lemma~\ref{lem:hist-impulse} every term in~\eqref{eq:hist-gap}
contributes with the same sign. Hence
\[
 q^\top(y_T-x_T)\ge\frac{\eta\rho^2}{16}\sum_{j=1}^n j a^j .
\]
By construction \(n(1-a)\le1\). Bernoulli's inequality gives
\(a^{j-1}\ge1-(j-1)(1-a)\) for \(j\ge1\), including \(a=0\)
with the usual convention \(a^0=1\). Summing this linear lower bound,
\begin{align*}
 \sum_{j=1}^n j a^j
 &\ge a\left(\frac{n(n+1)}2
          -(1-a)\frac{(n-1)n(n+1)}3\right)\\
 &\ge a\,\frac{(n+1)(n+2)}6 \ge a n^2/16 .
\end{align*}
We retain the last, coarser inequality to match the formal constant.
It gives an answer gap of at least \(\eta\rho^2 a n^2/256\).
Finally \(L\le2n\), so
\[
 \sqrt L\le4\eta n,\qquad
 \min\{1,L\delta^2\}\le8\rho^2n .
\]
For the second inequality use \(8\rho^2 n=\min\{8n\delta^2,1\}\).
Multiplication gives \(F\le32a\eta\rho^2 n^2\), which proves the
claimed \(F/8192\) bound.
\end{proof}

This construction chooses the sequence after the parameters are fixed.
The theorem concerns the worst error over the specified interface.
It makes no distributional assumption about inputs and gives no
frequency estimate for such sequences in a trained model.

\subsection{How much can two alternating keys erase?}

The two keys above have the same component along \(q\). This lets us
turn a sequence of unit writes into pure erasures by changing the
initial state and measuring deviations from it.

\begin{corollary}[Worst erasure error]\label{cor:erase-order}
Under the assumptions of Theorem~\ref{thm:hist-erase}, let \(T\ge2\)
and \(\|r_j\|\le\delta\) for all \(j\), where \(\delta\ge0\). Put
\(G=\min\{1,(T-1)\delta^2\}\). Every answer error is at most \(2G\).
For each such \(T,\delta\), an error of at least \(G/16384\) occurs in
three dimensions with the \(xy\)-plane, \(x_0=y_0=q=e_2\), two
alternating keys and all \(\beta_j=1/2\).
\end{corollary}

\leanlabel{History.erasure\_lower in Memory/EraseLower.lean}
\begin{Verbatim}[fontsize=\small]
theorem erasure_lower (hd : 0 ≤ δ) (T : ℕ) (hT : 2 ≤ T) :
    ∃ p : Params 1 δ,
      min 1 (((T-1 : ℕ):ℝ)*δ^2) / 16384 ≤
        |⟪query,eraseRun id query (eraseWord p T) -
          eraseRun plane.P query (eraseWord p T)⟫| := by
\end{Verbatim}

\begin{proof}
Since \(0\le d_j\le\delta^2\), the square root in
Theorem~\ref{thm:hist-erase} is at most \(\sum_j d_j\le T\delta^2\).
Together with the bound \(2\) and \(T\le2(T-1)\), this gives \(2G\).

For the example take \(a=1\), hence \(n=T-1\), in
\eqref{eq:hist-parameters}. Denote the full and projected states
from the unit writes by \(X_j,Y_j\). Both start at zero.
For \(u=k_j\) or \(u=Pk_j\) we have \(u^\top q=\eta\).
Thus the erasure operator \(A_u=I-uu^\top/2\) satisfies
\[
 A_u(q-\eta z)=q-\eta\bigl(A_u z+u/2\bigr).
\]

\begin{plate}
\begin{tikzpicture}[>=Stealth,font=\small]
 \node[draw=Ocean,thick,minimum width=26mm] (z) at (0,0) {\(z\)};
 \node[draw=Ocean,thick,minimum width=38mm] (w) at (7.4,0) {\(A_u z+u/2\)};
 \node[draw=Pine,thick,minimum width=26mm] (x) at (0,-1.65) {\(q-\eta z\)};
 \node[draw=Pine,thick,minimum width=38mm] (y) at (7.4,-1.65) {\(q-\eta(A_u z+u/2)\)};
 \draw[->,Ocean,thick] (z)--node[above] {write one} (w);
 \draw[->,Pine,thick] (x)--node[below] {erase along \(u\)} (y);
 \draw[->,Ember,thick] (z)--(x);
 \draw[->,Ember,thick] (w)--(y);
 \node[Ember] at (3.5,-.825) {\(z\mapsto q-\eta z\)};
\end{tikzpicture}
\captionof{figure}{Both paths give the same state. The orange map sends
zero to \(q\) and scales every answer difference in magnitude by \(\eta\).
The same map works for the original and projected keys.}
\end{plate}

Induction now gives \(x_j=q-\eta X_j\) and \(y_j=q-\eta Y_j\).
Using the bound before the final rescaling in the proof of
Theorem~\ref{thm:history}, we obtain
\[
 |q^\top(x_T-y_T)|
 =\eta|q^\top(X_T-Y_T)|
 \ge\frac{(\eta^2 n)(\rho^2 n)}{256}
 =\frac{\min\{8n\delta^2,1\}}{16384}
 \ge\frac{G}{16384}.
\]
\end{proof}

\section{What the bounds measure}

\key{Realization.}
A linear readout pairs a past with a future test. Factoring such a pairing
is classical in the theory of weighted automata
\cite[Prop.~4.2 and Thm.~4.3]{balle}. For one transposed row of
\eqref{eq:obs-write}, use the switched matrices
\(A_i=a_i I-c_i w_i k_i^\top\), \(B_i=b_i w_i\) and output \(Q^\top\).
The reachable span is \(\operatorname{span}W\). Each generator occurs
in one step and each \(A_i\) preserves the span. The usual reduction to
a reachable and observable linear system
\cite[Thm.~3 and Procedures 2--4]{petreczky} therefore gives the rank
of the restricted pairing once the test space is identified.

Two further facts matter for the continuous minimum. The rank-one
corrections let a graph determine the tests, even with a bound on their
length. And one fixed word fills the whole quotient. A span assembled
from many different words would give no such guarantee. It is the fixed
word that forces a nonlinear continuous encoder to carry all the real
coordinates at once.

\key{Projection and rotation.}
Delta-rule writes in fast weights were developed in~\cite{schlag}.
The two recurrences in~\eqref{eq:hist-write} compare the same update
before and after an orthonormal change to fewer coordinates. In the
notation of~\cite{spare}, a basis matrix \(U\) with \(U^\top U=I\)
gives our \(P=UU^\top\) after lifting the stored row. SPARE selects
directions from recurrent \emph{states}. The counterexample in
Theorem~\ref{thm:rotation} concerns fitting a plane to \emph{keys}.

Rotation caused by successive projections is a known geometric effect
\cite{facchi}. In particular, Burgarth et al.~\cite[Eqs.~(19)--(22)]{burgarth}
already rotate a two-plane in three dimensions. Their moving normal
traces a fixed latitude. General first-order product estimates also exist
\cite[Thm.~5.1]{mobus}. Here both the latitude and the number of turns
vary. The explicit accumulated error \(Th^2=\pi^2/(T\delta^2)\)
compares the two discrete evolutions at the same length, for the unique
plane preferred by the key second moment.

\key{What is being optimized.}
Balanced truncation can bound an induced input--output energy norm
under Gramian hypotheses~\cite[Thm.~6]{balanced}.
For delta memories, Sab\u{a}u~\cite[Thm.~1]{sabau} studies an expected
retained link under independent, identically distributed transitions.
Square-root growth of state norm already appears for a regulated
recurrence in~\cite[Props.~4.1--4.2]{kda}. Theorem~\ref{thm:history}
instead bounds a terminal difference with per-write constraints.
The factor \(\min(1,L\delta^2)\) measures how much of the state scale
can return as error. Changing the read interface can remove this factor.
For example, with \(q=e_3\) outside the retained \(xy\)-plane, one
unit write along \((\sqrt{1-\delta^2},0,\delta)\), \(0<\delta\le1\),
already produces error \(\delta\).

\section{Conclusion}
For unconstrained real values at fixed write labels, mark the writes
that can influence a query and follow the graph backwards. Pair their
nonzero-coefficient correction keys and the queries with all write directions.
The rank of this matrix is the exact storage per row in real coordinates. At a boundary with
\(H\) writes left, only paths of length less than \(H\) supply extra tests.
The criterion for projecting the original recurrence is stricter than
the rank calculation. With symmetric writes and nonzero corrections,
every active key must survive intact and no inactive key may become
directly visible.

For bounded inputs the discarded norm of a key does control short
histories. Information must leave and re-enter the retained subspace.
The resulting two factors of the discarded norm explain both the
short-time quadratic dependence and its loss after order \(\delta^{-2}\)
steps. Scalar forgetting limits the time available for this return.
Fresh writes also raise the accessible state norm to order \(\sqrt L\).
Two alternating keys attain the resulting order of error, while a
rotating family can drive the erasure gap arbitrarily close to two.
These are guarantees and examples for specified input sequences. A
model driven by text can restrict which sequences occur.

\clearpage
\subsection*{Reproduction and contributions}
The ancillary project uses Lean 4.37.1 and Mathlib revision
\texttt{58f6e1abecd1}. In the directory containing \texttt{lakefile.toml}
run \texttt{lake update}, \texttt{lake exe cache get} and \texttt{lake build}.
The included proof of the cube fixed point theorem is due to
harfe~\cite{harfe}. The three files retain their MIT notices.
The checks in \texttt{Memory/Audit.lean} report only propositional
extensionality, classical choice and quotient soundness. The formalization
uses covectors for the rows in the realization problem and real inner
product spaces for the error bounds. The rotating example uses three
explicit coordinates.

Ivan Litvak is the responsible contributor. He set the task, provided
resources and directed the preparation of this article. Codex developed the
mathematical notes and arguments, checked sources, wrote and ran the Lean
proofs, prepared the figures and wrote the manuscript. The resource count
in the abstract covers five identified proof tasks. It omits earlier research
and concurrent work by the main agent. It measures neither elapsed time
for the article nor total inference cost.

\begingroup
\small
\setlength{\parskip}{1pt}

\endgroup

\end{document}